\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=152mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Banach space embedding into every Lp below one but not into L1},pdfsubject={Kwapien's problem on isomorphic embeddings}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\DeclareMathOperator{\Var}{Var}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\title[Banach space embeddings below one]
{A Banach space embedding into every $L_p$\\
with $0<p<1$ but not into $L_1$}

\date{12 December 2026}

\begin{document}
\begin{abstract}
We construct a separable Banach space $X$ which embeds into
$L_p(0,1)$ for every $0<p<1$ but into no $L_1$ space. For all
sufficiently large integers $m$, $X$ contains a $1$-complemented
subspace of dimension $m^4+m$ whose least linear distortion in
$L_1$ is at least $c\sqrt{\log m}$ for an absolute constant $c>0$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

We first work over the real field. For $0<p\le1$ let $L_p=L_p(0,1)$,
with Lebesgue measure and the usual functional
\[
 \|f\|_p=\left(\int_0^1|f(t)|^p\,dt\right)^{1/p}.
\]
We write $L_0$ for the space of measurable functions on $(0,1)$
modulo equality almost everywhere, with the topology of convergence
in measure. An embedding is a linear homeomorphism onto its range.
For an operator $J$ from a Banach space $Y$ into $L_p(\mu)$, $p>0$,
this means that there are constants $0<a\le b<\infty$ such that
\[
 a\|y\|_Y\le\|Jy\|_{L_p(\mu)}\le b\|y\|_Y
 \qquad(y\in Y).
\]
Its distortion is the least possible ratio $b/a$. We denote by
$d_1(Y)$ the infimum of the distortions of embeddings of $Y$ into
$L_1(\mu)$ over all measure spaces, with $\inf\varnothing=\infty$.

Kwapie\'n asked whether every Banach space which embeds into $L_0$
is isomorphic to a subspace of $L_1$ \cite[p.~469]{kwapien}.
By the factorization theorem of Nikishin, a Banach subspace of $L_0$
embeds into $L_p$ for every $0<p<1$ \cite[pp.~305--306]{kalton}.
Kalton proved that $Y$ embeds into $L_1$ if and only if
$\ell_1(Y)$ embeds into $L_0$ \cite[Theorem~3.4]{kalton}.
For the distinction between the isometric and isomorphic questions
see \cite[\S1]{kk}. The finite-dimensional question asks whether a
bound on the distortion in a fixed $L_p$, $0<p<1$, gives a bound
on $d_1(Y)$ independent of $\dim Y$. Its relation to sketching
norms is discussed in \cite[pp.~892--893]{akr}.

\begin{theorem}\label{thm:main}
There are a separable Banach space $X$, a linear map $J:X\to L_0$,
an integer $m_0\ge6$ and a constant $c>0$ with the following
properties. For every $0<p<1$ there are $0<a_p\le b_p<\infty$ such that
\[
 a_p\|x\|_X\le\|Jx\|_p\le b_p\|x\|_X
 \qquad(x\in X).
\]
For every integer $m\ge m_0$ there is a projection of norm one on
$X$ whose range $E_m$ satisfies
\[
 \dim E_m=m^4+m,\qquad d_1(E_m)\ge c\sqrt{\log m}.
\]
\end{theorem}

\begin{corollary}\label{cor:endpoint}
There is a separable Banach space which embeds into $L_0$ and into
every $L_p$, $0<p<1$, and which does not embed into any $L_1(\mu)$.
The assertion holds over both the real and the complex field.
\end{corollary}

\begin{proof}
Let $X$ and $J$ be as in Theorem~\ref{thm:main}. The restriction of
an embedding of $X$ into $L_1(\mu)$ to each $E_m$ would give a common
upper bound on $d_1(E_m)$. To check the assertion about $L_0$, fix
$0<p<q<1$. For $\|x\|_X=1$ and $0<t<a_p$, H\"older's inequality gives
\[
 a_p^p\le\int_0^1|Jx|^p
 \le t^p+b_q^p\,|\{s:|Jx(s)|>t\}|^{1-p/q}.
\]
Thus $J$ maps the unit sphere uniformly away from zero in measure.
By homogeneity the inverse on $J(X)$ is continuous at zero. Continuity
of $J$ into $L_0$ follows from the upper $L_p$ estimate.

On $X+iX$ use the complex norm
\[
 \|x+iy\|=\sup_{\theta\in\R}\|x\cos\theta-y\sin\theta\|_X .
\]
This norm lies between $\max(\|x\|_X,\|y\|_X)$ and
$\|x\|_X+\|y\|_X$, so the space is complete. The complex linear map
$x+iy\mapsto Jx+iJy$ satisfies the required estimates by the
pointwise bounds
\[
 \max(|Jx|,|Jy|)\le |Jx+iJy|\le |Jx|+|Jy|.
\]
A complex $L_1$ embedding restricted to $X$ would give a real
$L_1$ embedding by placing the real and imaginary parts on disjoint
copies of the measure space.
\end{proof}

We describe the norm of one of the spaces $E_m$. Put $n=m^4$ and
$L=\log m$, where all logarithms are natural. Let
$Q:\R^n\to\R^m$ have unit columns $v_1,\ldots,v_n$. We use
$\|\cdot\|_2$ for the Euclidean norm in either space. On
$\R^n\times\R^m$ set
\begin{equation}\label{eq:block}
 N_m(a,b)=\inf_{a=x+z}
 \bigl(\|x\|_1+\sqrt m\,\|z\|_2+\|b+LQz\|_2\bigr).
\end{equation}
The two choices $z=0$ and $z=a$ give
\begin{equation}\label{eq:two}
 N_m(a,0)\le\|a\|_1,\qquad
 N_m(a,-LQa)\le\sqrt m\,\|a\|_2 .
\end{equation}
To see the choice of constants, take $U$ uniformly distributed on
$(0,1)$ and put $P=\min(U^{-1},m)$. Then
\[
 \E(P-1)=\log m,\qquad \E P^2=2m-1,\qquad
 \E P^p\le(1-p)^{-1}\quad(0<p<1).
\]
For independent copies $P_i$ of $P$, the sum
$\sum_i a_i(P_i-1)v_i$ has mean $LQa$. Adding the second coordinate
of $(a,-LQa)$ centers the sum. Its second moment then gives the
desired bound.
For the first choice we truncate each summand separately and use
a bound on the pairwise inner products of the columns to estimate
the mean of the truncated sum.

Section~\ref{sec:embedding} carries out these estimates on the full
space of finitely supported sequences over all the blocks.
Section~\ref{sec:proof} gives two additional conditions on the columns.
Under these conditions the two inequalities in \eqref{eq:two}
force every contraction into $L_1$ to be small on at least one unit
vector in $\{0\}\times\R^m$.

\section{An embedding by truncated random variables}\label{sec:embedding}

Fix $m_0\ge6$. For each $m\ge m_0$ take a set $I_m$ of cardinality
$m^4$, with the sets pairwise disjoint, and write $I=\bigcup_{m\ge m_0}I_m$.
For $i\in I_m$ choose a unit vector $v_i$ in the summand indexed by
$m$ of the Hilbert space
\[
 H=\left(\bigoplus_{m\ge m_0}\R^m\right)_2.
\]
Throughout this section the only condition on these vectors,
apart from their normalization and the choice of summand, is
\begin{equation}\label{eq:coherence}
 |\langle v_i,v_j\rangle|\le(\log m)^{-2}
 \qquad(i,j\in I_m,\ i\ne j).
\end{equation}
For $i\in I_m$ put $m_i=m$ and $L_i=\log m_i$. Let $H_0$ consist of
the elements of $H$ with finitely many nonzero components.
For $z\in c_{00}(I)$ define
\[
 Dz=(\sqrt{m_i}\,z_i)_{i\in I},\qquad Mz=\sum_{i\in I}L_i z_i v_i .
\]
On $X_0=c_{00}(I)\times H_0$ put
\begin{equation}\label{eq:norm}
 N(a,b)=\inf_{a=x+z}\bigl(\|x\|_1+\|Dz\|_2+\|b+Mz\|_H\bigr),
\end{equation}
where $x,z\in c_{00}(I)$. We use $D$ and $M$ only on finitely
supported vectors.

For $u\in c_{00}(I)$, expansion of the square and
\eqref{eq:coherence} give
\begin{equation}\label{eq:gram}
 \left\|\sum_i u_i v_i\right\|_H^2
 \le\sum_i |u_i|^2+
 \sum_{m\ge m_0}\frac1{(\log m)^2}
       \left(\sum_{i\in I_m}|u_i|\right)^2 .
\end{equation}
Taking $u_i=L_i z_i$ and using $L_i^2\le m_i$ gives
$\|Mz\|_H^2\le\|Dz\|_2^2+\|z\|_1^2$. If $a=0$, then $x=-z$ in
\eqref{eq:norm}, so
\[
 \|b\|_H\le\|b+Mz\|_H+\|Dz\|_2+\|x\|_1.
\]
Taking $x=z=0$ gives the opposite bound for the infimum. Hence
\begin{equation}\label{eq:horizontal}
 N(0,b)=\|b\|_H,\qquad N(a,b)\ge\|a\|_\infty ,
\end{equation}
where the second assertion follows from
$\|x+z\|_\infty\le\|x\|_1+\|Dz\|_2$. Scaling decompositions gives
homogeneity, and adding them gives the triangle inequality.
Thus $N$ is a norm.

Let $X$ be the completion of $(X_0,N)$. The coordinate projection
onto any block does not increase any of the three terms in
\eqref{eq:norm}, since $M$ maps the coordinates in $I_m$
into the summand $\R^m$ of $H$. It follows that the restriction of
$N$ to the block is \eqref{eq:block} and that the projection extends
to a projection of norm one on $X$. The space $X$ is separable since
the algebraic sum of the countably many finite-dimensional blocks
is dense in $X$.

Let $(U_i)_{i\in I}$ be independent random variables uniformly
distributed on $(0,1)$. Put
\[
 P_i=\min(U_i^{-1},m_i),\qquad R_i=P_i-1,\qquad
 G=H\oplus_2\ell_2(I).
\]
For $(a,b)\in X_0$ define the $G$-valued random variable
\begin{equation}\label{eq:T}
 T(a,b)=\left(b+\sum_i a_iR_i v_i,\ (a_iP_i)_{i\in I}\right).
\end{equation}
For $0<p<1$ write $\|Y\|_{p,G}=(\E\|Y\|_G^p)^{1/p}$.
We shall use the subadditivity of $\|\cdot\|_{p,G}^p$.
The constants denoted by $C_p$ may change from line to line and
depend only on $p$.

\begin{lemma}\label{lem:upper}
For $0<p<1$ and $x,z\in c_{00}(I)$,
\[
 \|T(x,0)\|_{p,G}\le C_p\|x\|_1,\qquad
 \|T(z,-Mz)\|_{p,G}\le2\|Dz\|_2.
\]
\end{lemma}

\begin{proof}
For $t\ge1$ integration over $(0,1/t)$ and $(1/t,1)$ gives
\begin{equation}\label{eq:moments}
 \E\min(U_i^{-1},t)=1+\log t,\qquad
 \E\bigl[\min(U_i^{-1},t)^2\bigr]=2t-1 .
\end{equation}
In particular $\E R_i=L_i$. Independence and centering in the
first component of $T(z,-Mz)$ give
\[
 \|T(z,-Mz)\|_{p,G}^2\le\E\|T(z,-Mz)\|_G^2
 =\sum_i z_i^2\bigl(\Var(R_i)+\E P_i^2\bigr)
 \le4\|Dz\|_2^2.
\]

For the first estimate we may assume $\|x\|_1=1$ and sum only
over the support of $x$. Put
\[
 s_i=|x_i|,\qquad \tau_i=\min(m_i,s_i^{-1}),\qquad
 \widehat P_i=\min(U_i^{-1},\tau_i).
\]
Let $\widehat T$ be given by \eqref{eq:T} at $(x,0)$ with $P_i$
replaced by $\widehat P_i$ and $R_i$ by $\widehat P_i-1$.
The mean of its first component is $\sum_i x_i\log(\tau_i)v_i$.
Since $\log\tau_i\le\min(L_i,\log(1/s_i))$, \eqref{eq:gram} gives
\[
 \begin{split}
 \left\|\sum_i x_i\log(\tau_i)v_i\right\|_H^2
 &\le\sum_i s_i^2\log^2(1/s_i)
       +\sum_{m\ge m_0}\left(\sum_{i\in I_m}s_i\right)^2\\
 &\le\frac4{e^2}\sum_i s_i+\left(\sum_i s_i\right)^2\le2 .
 \end{split}
\]
Here we used $\sup_{0<s\le1}s\log^2(1/s)=4/e^2$.
By \eqref{eq:moments} and independence,
\[
 \E\|\widehat T\|_G^2
 \le 2+\sum_i s_i^2\bigl(\Var(\widehat P_i)+\E\widehat P_i^2\bigr)
 \le 2+4\sum_i s_i^2\tau_i\le6.
\]
The remaining terms are $x_i(P_i-\widehat P_i)(v_i,e_i)$, where
$e_i$ is the $i$th unit vector of $\ell_2(I)$. We have
$\|(v_i,e_i)\|_G=\sqrt2$ and
$0\le P_i-\widehat P_i\le U_i^{-1}\mathbf1_{\{U_i<s_i\}}$.
Consequently
\[
 \E\|T(x,0)-\widehat T\|_G^p
 \le 2^{p/2}\sum_i s_i^p\int_0^{s_i}u^{-p}\,du
 =\frac{2^{p/2}}{1-p}.
\]
Adding this bound to $6^{p/2}$ proves the first assertion.
\end{proof}

\begin{proposition}\label{prop:embedding}
Assume \eqref{eq:coherence}. There is a linear map $J:X\to L_0$
such that, for each $0<p<1$,
\[
 a_p\|u\|_X\le\|Ju\|_p\le b_p\|u\|_X\qquad(u\in X),
\]
where $a_p,b_p>0$ depend only on $p$.
\end{proposition}

\begin{proof}
Fix $0<p<1$. For any decomposition $a=x+z$ in \eqref{eq:norm}
we have the identity
\begin{equation}\label{eq:decomposition}
 T(a,b)=T(x,0)+T(z,-Mz)+(b+Mz,0).
\end{equation}
By Lemma~\ref{lem:upper} and the inequality
$\sum_{j=1}^3 t_j^p\le3^{1-p}(\sum_{j=1}^3t_j)^p$ for $t_j\ge0$,
\[
 \|T(a,b)\|_{p,G}\le C_p\bigl(\|x\|_1+\|Dz\|_2+\|b+Mz\|_H\bigr).
\]
Taking the infimum gives the upper estimate for $T$.

To prove the reverse estimate, first suppose $a\ne0$. By scaling
$(a,b)$ we may arrange that
\begin{equation}\label{eq:scale}
 \sum_i\min(t_i,m_i t_i^2)=1,\qquad t_i=|a_i|.
\end{equation}
Indeed, the sum for $\lambda a$ is continuous and strictly increasing
from zero to infinity as $\lambda$ increases from zero to infinity.
In particular $t_i\le1$ in \eqref{eq:scale}. Put
$Z_i=\min(1,t_i^2 P_i^2)$. If $t_i\ge1/m_i$, then $Z_i=1$ on
$\{U_i\le t_i\}$, so $\E Z_i\ge t_i$. If $t_i<1/m_i$, then
$\E Z_i=t_i^2(2m_i-1)\ge m_i t_i^2$ by \eqref{eq:moments}.
Thus $\sum_i\E Z_i\ge1$.

The second component of \eqref{eq:T} gives a lower bound independent
of $b$. Since $s^{p/2}\ge\min(1,s)$ for $s\ge0$ and
$1-\prod_i(1-Z_i)\le\min(1,\sum_i Z_i)$, independence gives
\begin{equation}\label{eq:away}
 \begin{split}
 \E\|T(a,b)\|_G^p
 &\ge\E\left(\sum_i t_i^2P_i^2\right)^{p/2}
 \ge \E\min\left(1,\sum_i Z_i\right)\\
 &\ge 1-\prod_i(1-\E Z_i)
 \ge 1-\exp\left(-\sum_i\E Z_i\right)\ge1-e^{-1}.
 \end{split}
\end{equation}
All sums and products here may be taken over the support of $a$.

Set $x_i=a_i$ when $t_i\ge1/m_i$ and $x_i=0$ otherwise, and take
$z=a-x$. The normalization \eqref{eq:scale} now reads
\[
 \|x\|_1+\|Dz\|_2^2=1.
\]
Solving \eqref{eq:decomposition} for the constant vector and applying
Lemma~\ref{lem:upper} and \eqref{eq:away} gives
\[
 \|b+Mz\|_H^p
 \le\|T(a,b)\|_{p,G}^p+C_p
 \le\left(1+\frac{C_p}{1-e^{-1}}\right)\|T(a,b)\|_{p,G}^p .
\]
Consequently $N(a,b)\le 2+\|b+Mz\|_H\le C_p\|T(a,b)\|_{p,G}$.
Homogeneity removes the normalization, and for $a=0$ the two
quantities agree by \eqref{eq:horizontal}.

Let $(g_j)_{j\ge1}$ be independent standard Gaussian variables
independent of the family $(U_i)_{i\in I}$. We may take both families
on $(0,1)$, by dividing the binary digits into countably many
disjoint infinite sets and applying the Gaussian quantile function
to the resulting uniforms as needed. In the canonical orthonormal
basis of $G$ put
\[
 J_0(a,b)=\sum_j g_j T(a,b)_j\qquad((a,b)\in X_0).
\]
This is a finite sum for each $(a,b)\in X_0$. Conditionally on the
$U_i$, it is centered Gaussian with variance $\|T(a,b)\|_G^2$.
Hence
\[
 \|J_0(a,b)\|_p^p=\E|g_1|^p\,\|T(a,b)\|_{p,G}^p.
\]
For every $p$ the map $J_0$ extends to $X$ by completeness of $L_p$
for the metric $(f,g)\mapsto\|f-g\|_p^p$. Both estimates pass to the
extension. If $0<p<q<1$, the inclusion $L_q\to L_p$ is continuous
on this probability space, so the two extensions agree in $L_p$
by density of $X_0$. They thus define a single map $J:X\to L_0$.
\end{proof}

\section{Proof of the nonembedding theorem}\label{sec:proof}

We return to one block and write $n=m^4$ and $L=\log m$.
We first choose the columns of $Q$. The estimates below have to hold
for all unit vectors simultaneously, since the direction used in
the proof will depend on the values of the functions in $L_1(\mu)$.

\begin{lemma}\label{lem:columns}
For every sufficiently large integer $m$ there are unit vectors
$v_1,\ldots,v_n$ in $\R^m$ such that
$|\langle v_i,v_j\rangle|\le L^{-2}$ for $i\ne j$ and such that
every $w\in\R^m$ with $\|w\|_2=1$ satisfies
\begin{align}
 \sum_{i=1}^n|\langle v_i,w\rangle|^2
       &\ge\frac{n}{2m},\label{eq:second}\\
 \#\{i:|\langle v_i,w\rangle|>5\sqrt{L/m}\}
       &\le m^2.\label{eq:large}
\end{align}
\end{lemma}

\begin{proof}
Choose the columns $v_i$ independently and uniformly in
$\{-1/\sqrt m,1/\sqrt m\}^m$. For a fixed unit vector $w$,
\[
 \E\exp(\lambda\langle v_i,w\rangle)
 =\prod_{j=1}^m\cosh(\lambda w_j/\sqrt m)
 \le\exp(\lambda^2/(2m)).
\]
Applying Markov's inequality with $\lambda=mt$ to $w$ and $-w$ gives
\begin{equation}\label{eq:tail}
 \Prob\{|\langle v_i,w\rangle|>t\}\le2e^{-mt^2/2}\qquad(t>0).
\end{equation}
Condition on $v_j$ for $j\ne i$ and apply \eqref{eq:tail} with
$w=v_j$. The probability that the bound on the pairwise inner
products fails is at most $2n^2\exp(-m/(2L^4))$, which tends to zero.

Write $Qe_i=v_i$ and put $V=(m/n)QQ^*$. Each diagonal entry of $V$
is one. Each off-diagonal entry is an average of $n$ independent
symmetric signs. Thus, for the Hilbert--Schmidt norm,
\[
 \E\|V-I_{\R^m}\|_{\mathrm{HS}}^2=\frac{m(m-1)}n .
\]
As the operator norm is at most the Hilbert--Schmidt norm, the
probability that $\|V-I_{\R^m}\|>1/2$ tends to zero. On the
complementary event $\langle Vw,w\rangle\ge1/2$ for every unit
vector $w$, which proves \eqref{eq:second} on that event.

Put $r=\sqrt{L/m}$. Take a maximal $r$-separated subset
$\mathcal N$ of the unit sphere. The open balls of radius $r/2$
about its points are disjoint and lie in the ball of radius
$1+r/2$ about zero. Thus $\#\mathcal N\le(1+2/r)^m$, and maximality
makes $\mathcal N$ an $r$-net. For each fixed $u\in\mathcal N$,
\eqref{eq:tail} gives
$\Prob\{|\langle v_i,u\rangle|>4r\}\le2m^{-8}$.
By independence and a union bound, the probability of finding
$u\in\mathcal N$ and at least $m^2$ such indices is at most
\[
 (1+2/r)^m\binom{n}{m^2}(2m^{-8})^{m^2}
 \le(1+2/r)^m(2e\,m^{-6})^{m^2}=o(1).
\]
If $\|w-u\|_2\le r$, then $|\langle v_i,w\rangle|>5r$ implies
$|\langle v_i,u\rangle|>4r$. This proves \eqref{eq:large} off the
last exceptional event. The sum of the three exceptional
probabilities tends to zero, which proves the lemma.
\end{proof}

\begin{proposition}\label{prop:contraction}
Let $m\ge6$ and suppose that the columns of $Q$ satisfy the
conditions of Lemma~\ref{lem:columns}. If
$S:(\R^n\times\R^m,N_m)\to L_1(\mu)$ is linear with $\|S\|\le1$,
then for the standard unit vectors $f_j$ of $\R^m$ we have
\[
 \frac1m\sum_{j=1}^m\|S(0,f_j)\|_{L_1(\mu)}
 \le\frac{C}{\sqrt{\log m}},
\]
where $C$ is an absolute constant.
\end{proposition}

\begin{proof}
Let $e_i$ denote the standard unit vectors of $\R^n$. Fix measurable
representatives $A_i=S(e_i,0)$ and $B_j=S(0,f_j)$.
Write $A=(A_i)_{i=1}^n$, $B=(B_j)_{j=1}^m$ and put
\[
 F=A-LQ^*B .
\]
Then $\langle F,a\rangle$ represents $S(a,-LQa)$ for every
$a\in\R^n$. Consequently \eqref{eq:two} gives
\begin{equation}\label{eq:tests}
 \int\sum_{i=1}^n|A_i|\,d\mu\le n,\qquad
 \int|\langle F,a\rangle|\,d\mu\le\sqrt m\,\|a\|_2
 \quad(a\in\R^n).
\end{equation}

For a vector $\varepsilon$ of independent symmetric signs and a
fixed vector $y$ of the same dimension,
\[
 \E|\langle\varepsilon,y\rangle|\ge\frac1{\sqrt3}\|y\|_2.
\]
Indeed, for $Z=\langle\varepsilon,y\rangle$ we have
$\E Z^2=\|y\|_2^2$ and $\E Z^4\le3\|y\|_2^4$. Apply H\"older's
inequality in the form
$\E|Z|^2\le(\E|Z|)^{2/3}(\E|Z|^4)^{1/3}$.
Averaging the second inequality of \eqref{eq:tests} over
$a=\varepsilon\in\{-1,1\}^n$ gives
\begin{equation}\label{eq:F}
 \int\|F\|_2\,d\mu\le\sqrt{3mn}.
\end{equation}
We also need the estimate after applying $Q$. Take a vector
$\delta$ of $m$ independent symmetric signs. Using $a=Q^*\delta$
in \eqref{eq:tests} and $\E\|Q^*\delta\|_2^2=\sum_i\|v_i\|_2^2=n$,
we obtain
\begin{equation}\label{eq:QF}
 \begin{split}
 \int\|QF\|_2\,d\mu
 &\le\sqrt3\,\E\int|\langle F,Q^*\delta\rangle|\,d\mu\\
 &\le\sqrt{3m}\,\E\|Q^*\delta\|_2\le\sqrt{3mn}.
 \end{split}
\end{equation}
Both averages are finite sums.

At a point where $B\ne0$, set
\[
 w=\frac{B}{\|B\|_2},\qquad q=Q^*w,\qquad
 \eta=5\sqrt{L/m},\qquad D_w=\{i:|q_i|>\eta\}.
\]
By \eqref{eq:second}, \eqref{eq:large} and $|q_i|\le1$,
\[
 \sum_{i\notin D_w}q_i^2
 \ge\frac n{2m}-m^2\ge\frac n{3m}.
\]
The last inequality uses $n=m^4$ and $m\ge6$. Since
$A=F+L\|B\|_2q$ and $\langle q,F\rangle=\langle w,QF\rangle$,
\begin{equation}\label{eq:pointwise}
 \begin{split}
 \frac{Ln}{3m}\|B\|_2
 &\le L\|B\|_2\sum_{i\notin D_w}q_i^2\\
 &=\sum_{i\notin D_w}q_i A_i-\langle w,QF\rangle
                       +\sum_{i\in D_w}q_i F_i\\
 &\le \eta\sum_{i=1}^n|A_i|+\|QF\|_2+m\|F\|_2 .
 \end{split}
\end{equation}
Here the last sum in the equality is bounded in absolute value by
$(\#D_w)^{1/2}\|F\|_2$. The first and last expressions in
\eqref{eq:pointwise} satisfy the same inequality at points where
$B=0$. Integrating and using \eqref{eq:tests}--\eqref{eq:QF} gives
\[
 \frac{Ln}{3m}\int\|B\|_2\,d\mu
 \le 5n\sqrt{L/m}+(1+m)\sqrt{3mn}
 \le C n\sqrt{L/m}.
\]
Indeed, $(1+m)\sqrt{mn}/n=(1+m)m^{-3/2}\le2/\sqrt m$.
We conclude that
\[
 \frac1m\sum_{j=1}^m\|B_j\|_{L_1(\mu)}
 \le\frac1{\sqrt m}\int\|B\|_2\,d\mu
 \le\frac{C'}{\sqrt L}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose $m_0\ge6$ so that Lemma~\ref{lem:columns} applies for all
$m\ge m_0$. Fix one family of columns for each $m$ and form the
space $X$ of Section~\ref{sec:embedding}. The pairwise bounds in
Lemma~\ref{lem:columns} give \eqref{eq:coherence}, so
Proposition~\ref{prop:embedding} gives the required map $J$ on $X$.

The $m$th coordinate projection has norm one and its range $E_m$
is isometric to $(\R^{m^4}\times\R^m,N_m)$. Let $S:E_m\to L_1(\mu)$
be an embedding of distortion $\Delta$. After dividing $S$ by its
norm we have
\[
 \Delta^{-1}N_m(a,b)\le\|S(a,b)\|_{L_1(\mu)}\le N_m(a,b).
\]
Since $N_m(0,f_j)=1$ by \eqref{eq:horizontal},
Proposition~\ref{prop:contraction} gives
\[
 \frac1\Delta\le\frac1m\sum_{j=1}^m\|S(0,f_j)\|_{L_1(\mu)}
 \le\frac{C}{\sqrt{\log m}}.
\]
Taking the infimum of $\Delta$ over all embeddings proves the
assertion about $d_1(E_m)$.
\end{proof}

\section*{Acknowledgments}

The present manuscript was generated exclusively by GPT-Astra 6.3. It has so far undergone almost no human revision, and the mathematical arguments have not been subjected to systematic independent verification.

\end{document}